\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\KL}{\mathcal K}
\numberwithin{equation}{section}
\title{Translative cross-polytope packing bounds\\and applications to exceptional $abc$ triples}
\author{
    Achilleas Karras
    \thanks{Email: \href{mailto:wintermute.be@gmail.com}{wintermute.be@gmail.com}}
}
\date{January 2027}
\hypersetup{pdfauthor={Achilleas Karras},pdftitle={Translative cross-polytope packing bounds and applications to exceptional abc triples}}
\begin{document}
\maketitle
\begin{abstract}
Let $\Delta_1(n)$ denote the maximal density of a packing of $\R^n$ by translates of the unit cross-polytope. We combine an entropy estimate with orthogonal projections of a Hilbert space embedding and positive semidefinite kernels on spheres to prove
\[
 \limsup_{n\to\infty}\Delta_1(n)^{1/n}<0.6947.
\]
This improves Rankin's bound. Applying the new estimate to the congruence lattices used by van Frankenhuysen and Bright, we obtain infinitely many primitive triples $a+b=c$ with $R=\rad(abc)$ and
\[
 c>R\exp\left(6.787\frac{\sqrt{\log c}}{\log\log c}\right).
\]
Building on Dahmen's lattice-point approach to counting $abc$ hits, we give a lower bound uniform in the height cutoff and the required excess of $\log c$ over $\log R$. Let $F(t)$ count primitive triples with $1\le a\le b$ and $c>R^{1+1/t}$. By varying the sets of allowed primes and using coordinate compression to control repeated relations, we prove
\[
 \liminf_{t\to\infty}\frac{(\log t)^2}{t}\log F(t)>9.045.
\]
These bounds are unconditional. We also determine the leading exponent of the sum of the optimized determinant estimates, even when the exact congruence indices are used. This optimality statement applies only to those estimates. We conclude with two conjectures on $F(t)$ and a sufficient condition for the proposed upper bounds.
\end{abstract}

\section{Introduction and main results}
For $n\ge1$, the ball $B_1^n(r)=\{x\in\R^n:\sum_{i=1}^n|x_i|\le r\}$ is a cross-polytope. Let $\Delta_1(n)$ be the supremum of the upper densities of packings of $\R^n$ by translates of $B_1^n(1)$. For the problem in which rotations are also allowed, see Fejes T\'oth, Fodor and V\'igh \cite{FTFV}. An upper bound for $\Delta_1(n)$ forces a lattice of given determinant to contain short vectors in the $\ell_1$ norm. In the lattices considered here, these vectors encode solutions of $a+b=c$ with unusually small radical.

Rankin's bound \cite{Rankin}, in the form given by Sah, Sawhney, Stoner and Zhao \cite[Section~3.2, (3.1)]{SSSZ}, gives an upper bound of approximately $0.74284$ for $\limsup_n\Delta_1(n)^{1/n}$. Our argument uses the identity between $|x-y|$ and the squared distance between two vectors in a Hilbert space. For a suitable product measure, most points have predictable projection lengths in several mutually orthogonal subspaces. A positive semidefinite kernel bounds the number of packing centres in this region, while differential entropy controls its volume.

\begin{theorem}\label{main:packing}
Put $\rho_0=3.91342175$ (an exact terminating decimal). Then
\begin{equation}\label{main:delta}
 \limsup_{n\to\infty}\Delta_1(n)^{1/n}<\frac{e}{\rho_0}<0.6947.
\end{equation}
The sharper numerical inequality $e/\rho_0<0.694605$ is certified in Appendix~\ref{cert}.
\end{theorem}
Theorem~\ref{thm:packing} gives the underlying variational inequality. Even the elementary argument without spherical projections improves Rankin's bound (Proposition~\ref{prop:logistic}). Three projections give a bound below $0.6951$. Appendix~\ref{cert} certifies the refinement in \eqref{main:delta} by rational arithmetic.

We turn to number theory. Throughout, $a,b,c$ are positive integers with $a+b=c$, $a\le b$ and $\gcd(a,b)=1$. This primitivity condition is equivalent to pairwise coprimality. With $\rad(m)=\prod_{p\mid m}p$, set
\[
 R=\rad(abc),\qquad h=\log c,\qquad \mathfrak d=h-\log R,\qquad q=\frac{\log c}{\log R}.
\]
All logarithms are natural unless a base is indicated. We call a triple with $\mathfrak d>0$ an $abc$ hit. For $H>0$ and $D\ge0$, let
\[
 G_0(H,D)=\#\{(a,b,c):h\le H,\ \mathfrak d>D\}.
\]
Here and below counts are over primitive triples in the indicated order, so interchanging the summands does not produce a new triple.

\paragraph{From individual triples to counts.}
Stewart and Tijdeman \cite{ST} proved that for every $C<4$ there are infinitely many triples with $\mathfrak d>C\sqrt h/\log h$. Van Frankenhuysen \cite{VF} raised the constant to $6.068$ by a packing argument. Bright \cite{Bright} obtained $6.563$ by bounding the $\ell_1$ length of a short vector in a congruence lattice.

Dahmen \cite{Dahmen} had already used lattice-point counting to produce many $abc$ hits. He applied a generalization of Minkowski's theorem to count pairs of opposite nonzero lattice vectors and deduced that, for every fixed $\epsilon>0$ and all sufficiently large $B$,
\[
 G_0(\log B,0)\ge \exp\big((\log B)^{1/2-\epsilon}\big).
\]
Our refinement retains the reciprocal packing density in the lattice-point estimate (Lemma~\ref{lem:lattice}). This yields an explicit leading constant and controls how the count changes as the required defect $D$ increases, uniformly in $D$.

\begin{theorem}\label{extreme}
Let
\[
 K=\frac{2\rho_0}{e}=2.8793348\ldots,\qquad C_*=4\sqrt K=6.7874411\ldots .
\]
As $H\to\infty$, uniformly for all $D\ge0$,
\begin{equation}\label{main:height}
 \log(1+2G_0(H,D))\ge (C_*-o(1))\frac{\sqrt H}{\log H}-D.
\end{equation}
Consequently there exist infinitely many triples such that
\begin{equation}\label{main:extreme}
 \mathfrak d>C\frac{\sqrt h}{\log h}
\end{equation}
for each fixed $0<C<C_*$. Writing $N(B)=G_0(\log B,0)$ for the number of $abc$ hits of total at most $B$, one also has
\begin{equation}\label{main:N}
 \log N(B)\ge (C_*-o(1))\frac{\sqrt{\log B}}{\log\log B}\quad (B\to\infty).
\end{equation}
\end{theorem}
Taking $C=6.787$ in \eqref{main:extreme} improves Bright's constant by about $3.4\%$. At $D=0$, \eqref{main:N} strengthens Dahmen's lower bound. More generally, if $D=\lambda C_*\sqrt H/\log H$ with $0<\lambda<1$ fixed, then \eqref{main:height} gives $\log G_0(H,D)\ge ((1-\lambda)C_*-o(1))\sqrt H/\log H$.

Our third result concerns the distribution of quality. For positive real $t$, define
\begin{equation}\label{def:F}
 F(t)=\#\{(a,b,c):q>1+1/t\}=\#\{(a,b,c):\mathfrak d>h/(t+1)\}.
\end{equation}
The qualitative $abc$ conjecture is equivalent to the finiteness of $F(t)$ for every $t>0$. We allow $F(t)=\infty$ in all lower bounds. Kane \cite{Kane} studied counts up to a given height with separate radical restrictions on the three entries, obtaining matching power-law exponents in a range where the prescribed exponents sum to at least two. Bernert, Browning, Lichtman and Ter\"av\"ainen \cite{BLT} and Li \cite{Li} studied upper bounds for the exceptional set in bounded height ranges. In \eqref{def:F} we remove the height cutoff and ask how the count grows as the quality threshold decreases to one.

For $t>1$, write $T_t=t/(\log t)^2$, $\nu=KT_t$ and $P_0=\nu\log t$. The real scale $\nu$ is distinct from the integral packing dimension $n$ and the integer number $k$ of selected primes. The variable $s$ will parameterize the quantile in the packing argument. The letter $t$ always denotes the quality parameter in the arithmetic problem. For $d\ge0$, set
\[
 F(t;d)=\#\{(a,b,c):\mathfrak d>h/(t+1)+d\nu\}.
\]
\begin{theorem}\label{thm:many}
For $0\le d<1$, put
\[
 J_*(\beta)=\frac{\pi}{\sin(\pi/\beta)},\qquad
 \Psi(d)=\min_{\beta\ge2}\{J_*(\beta)-\beta d\}.
\]
Then
\begin{equation}\label{eq:many}
 \liminf_{t\to\infty}\frac{\log F(t;d)}{KT_t}\ge\Psi(d).
\end{equation}
More precisely, for every fixed $\epsilon>0$, there is a constant $C=C(\epsilon,d)$ such that at least $\exp((\Psi(d)-\epsilon)KT_t)$ distinct triples counted by $F(t;d)$ satisfy $h\le C\nu t$, have odd total $c$, and have both odd entries composed of primes at most $CP_0$, for all sufficiently large $t$. In particular,
\begin{equation}\label{main:F}
 \liminf_{t\to\infty}\frac{(\log t)^2\log F(t)}{t}\ge \pi K>9.045.
\end{equation}
\end{theorem}
The height and prime restrictions exhibit a finite family that already attains the stated lower bound. The factor $\pi$ comes from optimizing the choice of primes. The packing estimate enters only through $K$, so even $\Delta_1(j)\le1$ would give the coefficient $2\pi$ with $K=2$.

\paragraph{Why the choice of primes matters.}
An exponent vector can occur for every allowed prime set containing its support. Summing over those sets can therefore count the same relation exponentially many times. Our argument uses the saving in the radical when coordinates vanish. A projection inequality obtained by coordinate compression lets us combine such vectors into many distinct relations.

Theorem~\ref{thm:budget} identifies the precise scope of this improvement. We optimize the determinant estimate for each prime set and sum the estimates that guarantee a nonzero vector. The resulting sum has the same leading logarithmic exponent as our lower bound, even with exact dyadic congruence indices. This determines what those numerical estimates can yield by direct optimization. It gives no upper bound for $F(t)$.

Section~\ref{sec:packing} proves the packing inequality. Section~\ref{arithmetic} converts it into the height and defect estimate, and Section~\ref{sec:many} counts distinct triples across prime sets. Section~\ref{sec:conj} presents two conjectures on $F(t)$ and a weighted approach to their upper bounds. Appendix~\ref{cert} gives the numerical certificate.

\section{A variational upper bound for cross-polytope packing}\label{sec:packing}
Upper density may be measured in expanding cubes, as the limsup of the covered volume fraction. At fixed radius this agrees with the limsup of the number of centres in the cube multiplied by the ball volume and divided by the cube volume. The difference is a boundary term. We use the function
\[
 \beta_{\rm sph}(u)=\tfrac12\big((1-u^2)^{-1/2}-1\big),\qquad
 \KL(u)=(1+\beta_{\rm sph}(u))\log(1+\beta_{\rm sph}(u))-\beta_{\rm sph}(u)\log \beta_{\rm sph}(u)
\]
for $0<u<1$, with $\KL(0)=0$. This is the spherical-code exponent in natural logarithms associated with the Kabatiansky--Levenshtein bound \cite{KL,BN}.

\subsection{An elementary bound without spherical projections}
We first record the local counting principle used throughout the packing proof. Suppose $E\subset[-L,L]^n$ is measurable with positive volume and any subset of $E$ whose pairwise $\ell_1$ distances are at least $2r$ has cardinality at most $M$. If a packing by translates of $B_1^n(r)$ has $N_W$ centres in a cube of side $W$, integrate the number of these centres in $y+E$ over $y$ in the cube enlarged by $L$ on either side. Each centre contributes $\vol(E)$, while the integrand is at most $M$. Thus
\begin{equation}\label{eq:occupancy}
 N_W\vol(E)\le M(W+2L)^n,
 \qquad \Delta_1(n)\le \frac{M\vol(B_1^n(r))}{\vol(E)}.
\end{equation}
The second inequality follows by letting $W\to\infty$ at fixed $n$ and using dilation invariance. The same argument applies to the supremum of upper densities.

\begin{prop}[Elementary packing bound]\label{prop:logistic}
\[
 \limsup_{n\to\infty}\Delta_1(n)^{1/n}\le\frac{2}{e}=0.7357588\ldots .
\]
\end{prop}
\begin{proof}
Let $U$ be uniform on $(0,1)$, $Q_0(s)=\log(s/(1-s))$, and $X=Q_0(U)$. Its density satisfies $p(Q_0(s))=s(1-s)$, so $\E[-\log p(X)]=2$. For $s\in(0,1)$ define $Z_0(s)(y)=\ind_{\{s\le y\}}-y$ in $L^2((0,1),\dd y/[y(1-y)])$. Direct integration shows
\[
 \|Z_0(s)-Z_0(r)\|^2=|Q_0(s)-Q_0(r)|,
 \qquad \E\|Z_0(U)\|^2=1.
\]
Indeed, the difference is an indicator of the interval between $r$ and $s$ up to sign, and the expected squared value at $y$ is $y(1-y)$. For a fixed $0<\epsilon<\eta$, let $E_n\subset[-n^2,n^2]^n$ consist of points for which the averages of $-\log p(x_i)$ and $\|Z_0(Q_0^{-1}(x_i))\|^2$ differ from $2$ and $1$, respectively, by at most $\epsilon$. The weak law and the logistic tail bound imply that its product probability is $1-o(1)$; the density on this set is at most $e^{-n(2-\epsilon)}$. Hence $\vol(E_n)\ge (1-o(1))e^{n(2-\epsilon)}$.

For $M$ separated points in $E_n$ with pairwise distance at least $2n(1+\eta)$, put $Y_x=n^{-1/2}(Z_0(Q_0^{-1}(x_i)))_{i=1}^n$. Then $\|Y_x\|^2\le1+\epsilon$ and $\langle Y_x,Y_y\rangle\le\epsilon-\eta$ for distinct $x,y$. The inequality $\|\sum_x Y_x\|^2\ge0$ gives
\[
 0\le M(1+\epsilon)-M(M-1)(\eta-\epsilon),
 \qquad M\le1+\frac{1+\epsilon}{\eta-\epsilon}.
\]
Apply \eqref{eq:occupancy} with $r=n(1+\eta)$ and use $\vol(B_1^n(r))=(2r)^n/n!$. Stirling's formula and the lower bound on $\vol(E_n)$ give
\[
 \limsup_n\Delta_1(n)^{1/n}\le 2e(1+\eta)e^{-2+\epsilon}.
\]
Let $\epsilon\downarrow0$ and then $\eta\downarrow0$. This proof uses neither spherical codes nor numerical optimization.
\end{proof}

\subsection{The variational inequality}
\begin{theorem}[Variational packing inequality]\label{thm:packing}
Let $g_1,\ldots,g_k$ be orthonormal mean-zero real functions in $L^2(0,1)$, and $1>u_1\ge\cdots\ge u_k>0$. Write
\[
 v(s)=s(1-s),\qquad A_j(s)=\int_0^s g_j(x)\,\dd x,\qquad
 \Theta(s)=\sum_{j=1}^k u_j A_j(s)^2/v(s).
\]
Then $0\le \Theta\le u_1$ and
\begin{equation}\label{eq:rho}
 \limsup_{n\to\infty}\Delta_1(n)^{1/n}\le \frac{e}{\rho_*},\qquad
 \rho_* =\frac12\exp\left(2+\int_0^1-\log(1-\Theta(s))\,\dd s-\sum_{j=1}^k\KL(u_j)\right).
\end{equation}
The case $k=0$ is allowed with empty sums and $\Theta=0$ (use $u_1=0$ in bounds involving the largest weight).
\end{theorem}
\subsection{The polynomial used on each sphere}
A real kernel is positive semidefinite (PSD) if its matrix on every finite list of points is PSD. Write \(\mathbf 1\mathbf 1^{\mathsf T}\) for the all-ones matrix and \(\succeq\) for the PSD order. Products of kernels below are entrywise products.
\begin{lemma}\label{lem:sphere}
For fixed $0<u<1$ and $\theta>\beta_{\rm sph}(u)$, there exist polynomials $f_n$ such that on the unit sphere in $\R^n$, writing $z$ for the inner product of two points,
\[
 f_n(z)^2\succeq\mathbf 1\mathbf 1^{\mathsf T},\quad
 (z-u)f_n(z)^2\succeq0,\quad
 f_n(1)^2\le \exp\{n((1+\theta)\log(1+\theta)-\theta\log\theta+o(1))\}.
\]
The assertions hold for all sufficiently large $n$.
\end{lemma}
\begin{proof}
Let $P_i$ be the degree $i$ orthonormal Gegenbauer polynomial with positive leading coefficient for the probability law of a coordinate of a uniform sphere point. The spherical harmonic addition theorem \cite{DGS} makes $P_i(z)$ PSD and gives $P_i(1)^2=\dim\mathcal Y_i$, the dimension of degree $i$ spherical harmonics. In this normalization the recurrence \cite{DLMF} is $zP_i=c_iP_{i+1}+c_{i-1}P_{i-1}$, with $c_{-1}=0$ and
\[
 c_i=\sqrt{\frac{(i+1)(i+n-2)}{(2i+n-2)(2i+n)}}.
\]
For sufficiently large $n\ge3$, set $D_n=\lfloor\theta n\rfloor$, $L_n=\lfloor\sqrt n\rfloor$. Choose $w_i=0$ outside the last $L_n$ indices $D_n-L_n+1,\ldots,D_n$, and on those indices let
\[
 w_{D_n-L_n+r}=C_n\sin\frac{\pi r}{L_n+1},\quad 1\le r\le L_n,
 \qquad \sum_i w_i^2=1.
\]
Here $C_n>0$ is the normalizing constant and $f_n=\sum_{i=0}^{D_n}w_iP_i$. All coefficients of $f_n$ are nonnegative. Put $c_{\min}=\min_{D_n-L_n\le i\le D_n}c_i$. On the block the coefficient of $P_i$ in $(z-u)f_n$ is at least
\[
 c_{\min}(w_{i-1}+w_{i+1})-uw_i
 =\left(2c_{\min}\cos\frac{\pi}{L_n+1}-u\right)w_i.
\]
The expression in parentheses is positive for large $n$, since $c_{\min}\to\sqrt{\theta(1+\theta)}/(1+2\theta)$ and $2\sqrt{\theta(1+\theta)}/(1+2\theta)>u$ by the choice of $\theta$. Outside the block the Gegenbauer coefficients of $(z-u)f_n$ are nonnegative boundary terms or zero. Hence $f_n$ and $(z-u)f_n$ are PSD, and their entrywise product is PSD by the Schur product theorem. This is an explicit version of the spherical polynomial construction in the Kabatiansky--Levenshtein method. See also \cite{KL,BN}.

Represent $f_n(\langle x,y\rangle)$ by inner products of feature vectors $v_x,v_y$, using the addition theorem. Its square is the Gram kernel of $v_x\otimes v_x$. The spherical mean of these tensors has inner product $1$ with each tensor, because orthonormality gives $\int f_n(z)^2\,\dd\mu_n(z)=1$ for the coordinate law $\mu_n$. Its squared norm is therefore $1$. Subtracting the mean proves $f_n^2\succeq\mathbf1\mathbf1^{\mathsf T}$. Finally, Cauchy--Schwarz and the dimension formula give
\[
 f_n(1)^2\le\sum_{i=0}^{D_n}\dim\mathcal Y_i
 =\binom{n+D_n-1}{D_n}+\binom{n+D_n-2}{D_n-1}.
\]
Stirling's formula gives the asserted exponent.
\end{proof}

\subsection{An entropy bound with a Hilbert space remainder}
Let $v$, $A_j$ and $\Theta$ be as in Theorem~\ref{thm:packing}. Bessel's inequality applied to $\ind_{[0,s]}-s$ gives $\sum_j A_j(s)^2\le v(s)$, so $0\le\Theta\le u_1$. Put
\[
 W(s)=v(s)-\sum_j u_j A_j(s)^2=v(s)(1-\Theta(s)).
\]
For any positive quantile derivative $Q'$ for which the integrals below exist, Jensen's inequality gives
\[
 \frac{\int_0^1 WQ'\,\dd s}{\exp(\int_0^1\log Q'\,\dd s)}
 \ge \exp\left(\int_0^1\log W\,\dd s\right),
\]
with equality when $WQ'$ is constant. The left side is the ratio of the upper bound for the Hilbert space remainder to the entropy volume factor. Thus the natural choice, optimized for this intermediate estimate, is
\begin{equation}\label{eq:quantile}
 Q(1/2)=0,\qquad Q'(s)=\frac1{W(s)}.
\end{equation}
Since $1/v\le Q'\le 1/((1-u_1)v)$, $Q$ is strictly increasing, onto $\R$, and has at most logarithmic growth at the ends. For $U$ uniform on $(0,1)$ and $X=Q(U)$, its density satisfies $p_X(Q(s))=1/Q'(s)$ almost everywhere, and its differential entropy is
\[
 \mathfrak h=\E[-\log p_X(X)]=2+\int_0^1-\log(1-\Theta(s))\,\dd s.
\]
Work in the real Hilbert space $\mathcal V=L^2((0,1),Q'(s)\,\dd s)$ and define
\[
 \Phi(Q(r))(s)=\ind_{\{r\le s\}}-s,\qquad Z(r)=\Phi(Q(r)).
\]
The vectors are square integrable because for fixed $r\in(0,1)$ their squares vanish quadratically near the endpoints. For $r<r'$ the difference is an interval indicator up to endpoints, giving $\|\Phi(x)-\Phi(y)\|^2=|x-y|$. Fubini's theorem yields $\E\Phi(X)=0$ and
\[
 \tau=\E\|\Phi(X)\|^2=\int_0^1v(s)Q'(s)\,\dd s<\infty.
\]
The mean-zero property of $g_j$ gives the Hilbert space identity $A_j=\int_0^1 g_j(r)Z(r)\,\dd r$. This integral exists by Cauchy--Schwarz since $\int_0^1\|Z(r)\|^2\,\dd r=\tau$. The functions $A_j$ are linearly independent. Indeed, any linear relation in $\mathcal V$ also holds pointwise by continuity. Differentiating almost everywhere gives the same relation among the $g_j$.

Apply Gram--Schmidt in this order to the $A_j$, obtaining orthonormal $e_j\in\mathcal V$ with $\operatorname{span}(e_1,\ldots,e_i)=\operatorname{span}(A_1,\ldots,A_i)$ for each $i$. Set
\[
 \lambda_j=\int_0^1 |\langle Z(r),e_j\rangle|^2\,\dd r.
\]
These are positive, since Bessel's inequality implies $\lambda_j\ge|\langle A_j,e_j\rangle|^2>0$. Apply Bessel's inequality in $L^2(0,1)$ to each scalar function $r\mapsto\langle Z(r),e_j\rangle$, and sum over $j\le i$. The prefix-span property yields
\[
 \sum_{j=1}^i\lambda_j
 \ge \sum_{j=1}^i\sum_{\ell=1}^i|\langle A_\ell,e_j\rangle|^2
 =\sum_{\ell=1}^i\|A_\ell\|_{\mathcal V}^2.
\]
Multiply by $u_i-u_{i+1}\ge0$ (put $u_{k+1}=0$) and sum over $i$. Since $\sum_j\lambda_j\le\tau$ by Bessel in $\mathcal V$, we obtain
\begin{equation}\label{eq:budget}
 0<R_0:=\tau-\sum_j u_j\lambda_j
 \le\int_0^1\left(v-\sum_j u_j A_j^2\right)Q'\,\dd s=1.
\end{equation}
Here positivity follows from $u_1<1$ and $\tau>0$. The $\lambda_j$ need not be decreasing and no covariance operator is required. For $k=0$ use empty sums.

\begin{proof}[Proof of Theorem~\ref{thm:packing}]
Fix \(\eta>0\) and then take \(\epsilon>0\) sufficiently small. Form the set \(E_n\subset\R^n\) on which the three types of averages
\[
 \frac1n\sum_{i=1}^n-\log p_X(x_i),\qquad
 \frac1n\sum_i\|\Phi(x_i)\|^2,\qquad
 \frac1n\sum_i\langle\Phi(x_i),e_j\rangle^2\quad(1\le j\le k)
\]
are within \(\epsilon\) of \(\mathfrak h,\tau,\lambda_j\), respectively. Here the $e_j$ and $\lambda_j$ are the orthonormal vectors and second moments just constructed. Intersect with \([-n^2,n^2]^n\). The weak law and the exponential tails implied by \eqref{eq:quantile} give product probability \(1-o(1)\). Bounding its density on this set yields \(\vol(E_n)\ge (1-o(1))e^{n(\mathfrak h-\epsilon)}\).

Consider a finite set of points in \(E_n\) separated in \(\ell_1\) by at least \(2n(R_0+\eta)\). The vector $Y_x=n^{-1/2}(\Phi(x_i))_{i=1}^n$ in $\mathcal V^n$ splits into $k$ mutually orthogonal Euclidean blocks $n^{-1/2}(\langle\Phi(x_i),e_j\rangle)_{i=1}^n\in\R^n$, with remainder $r_x$ orthogonal to them. The squared length of $Y_x$ is between $\tau-\epsilon$ and $\tau+\epsilon$. Block \(j\) has length \(\sqrt{\lambda_j+O(\epsilon)}\) and a direction on the unit sphere in \(\R^n\). Let \(z_j(x,y)\) denote the inner product of the two directions. For distinct \(x,y\), the squared distance identity gives
\[
 \sum_j\lambda_j(z_j(x,y)-u_j)+\langle r_x,r_y\rangle
 \le -\eta+(k+1)\epsilon\le-\eta/2 .
\]
Indeed the full inner product is at most $\tau+\epsilon-(R_0+\eta)=\sum_j u_j\lambda_j-\eta+\epsilon$. Choose $\epsilon<\eta/(2(k+1))$ and, when $k>0$, $\epsilon<\min_j\lambda_j/2$. For the lengths, the product of two numbers in
\([\sqrt{\lambda_j-\epsilon},\sqrt{\lambda_j+\epsilon}]\) differs from \(\lambda_j\) by at most \(\epsilon\).
Multiply the kernel
\[
 \eta/2+\sum_j\lambda_j(z_j-u_j)+\langle r_x,r_y\rangle
 \quad\text{by}\quad \prod_j f_{n,j}(z_j)^2 ,
\]
using Lemma \ref{lem:sphere} with $\theta_j>\beta_{\rm sph}(u_j)$. The resulting matrix dominates \((\eta/2)\mathbf 1\mathbf 1^{\mathsf T}\) in PSD order. Indeed each $f_{n,j}^2$ is the all-ones matrix plus a PSD matrix, so expansion of their Schur product shows that the constant term dominates $(\eta/2)\mathbf1\mathbf1^{\mathsf T}$. Each spherical term is PSD by the second inequality of the lemma and the Schur product theorem, and the remainder is a Schur product with a Gram matrix. 

Off the diagonal the entries are nonpositive. On the diagonal they are at most \(O_{\eta,k,\tau}(1)\prod f_{n,j}(1)^2\). If $M$ is the cardinality, the all-ones vector gives a quadratic form of at least $(\eta/2)M^2$, and the nonpositive off-diagonal entries give an upper bound $M O_{\eta,k,\tau}(1)\prod_j f_{n,j}(1)^2$. Division proves $M\le O_{\eta,k,\tau}(1)\prod_j f_{n,j}(1)^2$.

Apply \eqref{eq:occupancy} at radius $n(R_0+\eta)$ with this occupancy bound. The ball volume is $2^n[n(R_0+\eta)]^n/n!$, and $\vol(E_n)\ge (1-o(1))e^{n(\mathfrak h-\epsilon)}$. At fixed $k,\eta,\epsilon,\theta_j$, let $n\to\infty$. Next let $\theta_j\downarrow\beta_{\rm sph}(u_j)$, $\epsilon\downarrow0$ and $\eta\downarrow0$. The result is
\[
 \limsup \Delta_1(n)^{1/n}
 \le 2eR_0\exp\left(\sum_j\KL(u_j)-\mathfrak h\right).
\]
Now use \eqref{eq:budget}. For \(k=0\) all products are empty and the remainder argument alone applies.
\end{proof}

\subsection{Three explicit modes and the refined bound}
For an easily checked numerical application, take $g_j(s)=\sqrt{2j+1}L_j(2s-1)$ for $j=1,2,3$, where $L_j$ is the Legendre polynomial with $L_j(1)=1$, and take
\[
 (u_1,u_2,u_3)=(0.274,0.053,0.021).
\]
Putting $x=2s-1$, direct integration gives
\[
 \Theta(s)=\frac{13299-10529x^2+905x^4-3675x^6}{64000}.
\]
The inequality $-\log(1-\Theta)\ge\sum_{r=1}^7\Theta^r/r$ and rational integration of monomials (the mean of $x^{2j}$ on $[-1,1]$ is $1/(2j+1)$) give
\[
 \int_0^1\sum_{r=1}^7\frac{\Theta(s)^r}{r}\,\dd s>0.16190710.
\]
The respective upper bounds on $\beta_{\rm sph}(u_j)$ are $0.019896604$, $0.000703733$ and $0.000110287$.
Each follows by squaring the defining inequality. The entropy function $(1+b)\log(1+b)-b\log b$ is increasing in $b>0$. The rational logarithm bounds in Appendix~\ref{cert} give the respective entropy upper bounds $0.0980324$, $0.0058125$, $0.0011153$. Their sum is $0.10496020$. In particular,
\[
 2+0.16190710-0.10496020=2.05694690>1+\log(2/0.695035).
\]
The independent certificate in Appendix~\ref{cert} verifies the decimal inequalities in this example. Theorem~\ref{thm:packing} now gives $\limsup_n\Delta_1(n)^{1/n}<0.695035$. With $K_3=2/0.695035$, these three modes alone yield $4\sqrt{K_3}>6.7853$ and $\pi K_3>9.04$ in the arithmetic applications. The larger orthonormal family in Appendix~\ref{cert} gives $\rho_*>\rho_0$, proving Theorem~\ref{main:packing}. We use the exact rational value of $\rho_0$ throughout the remaining sections.

\begin{prop}\label{prop:improve}
No finite orthonormal system with weights as in Theorem~\ref{thm:packing} maximizes the right-hand parameter $\rho_*$ among all finite admissible systems.
\end{prop}
\begin{proof}
Choose a further mean-zero unit vector $g$, orthogonal to the given system, and let $A(s)=\int_0^s g(x)\,\dd x$. Then $\lambda=\int_0^1 A(s)^2/v(s)\,\dd s$ is positive, since $A$ is continuous and its derivative is $g$ almost everywhere. The integrand is bounded by one by Bessel's inequality. Adding this direction with weight $u>0$ increases the integral of $-\log(1-\Theta)$ by at least $u\lambda$, while its cost $\KL(u)=O(u^2\log(1/u))$ is of smaller order. Taking $u$ small, also below the previous smallest weight if $k>0$, gives a strict improvement.
\end{proof}

\section{Short lattice vectors and the height count}\label{arithmetic}
\subsection{From packing density to a lattice counting bound}
\begin{lemma}\label{lem:lattice}
For every full-rank lattice $\Lambda\subset\R^j$ and every $H>0$, the number of lattice vectors in $B_1^j(2H)$, including zero, is at least
\begin{equation}\label{lattice:count}
 \frac{(2H)^j}{j!\,\det\Lambda\,\Delta_1(j)}.
\end{equation}
For all sufficiently large $j$, the numerator and density factor in \eqref{lattice:count} may be replaced by $(KH)^j$ and $1$, respectively, where $K=2\rho_0/e$.
\end{lemma}
\begin{proof}
Let $M$ be the number of lattice vectors in $B_1^j(2H)$. In a cube of side length $W$, successively select a lattice point and delete all remaining points at $\ell_1$ distance at most $2H$ from the selected point. At most $M$ points are deleted per selection. The number of selected points is at least $(W^j/\det\Lambda+o(W^j))/M$, by lattice point counting in expanding cubes. The translates of $B_1^j(H)$ about the selected points have disjoint interiors. Repeat this finite configuration periodically in each coordinate with period $W+2H$. Centres in different copies have $\ell_1$ distance at least $2H$, so the resulting packing has density at most $\Delta_1(j)$. On taking $W\to\infty$ at fixed $j,H,\Lambda$, this gives
\[
 \Delta_1(j)\ge \frac{\vol B_1^j(H)}{M\det\Lambda}.
\]
Use $\vol B_1^j(H)=(2H)^j/j!$ and \eqref{main:delta}. The large-$j$ threshold is independent of $H$ and $\Lambda$.
\end{proof}
The analogous shortest-vector implication for a full-rank lattice in dimension $j$ is $\lambda_1^{(1)}(\Lambda)\le (j!\det\Lambda\,\Delta_1(j))^{1/j}$, where $\lambda_1^{(1)}$ denotes its least nonzero $\ell_1$ length. By Stirling's formula and the strict inequality in \eqref{main:delta}, the right-hand side is at most $(j/\rho_0)(\det\Lambda)^{1/j}$ for sufficiently large $j$. This is the form of the lattice estimate entering Bright's argument \cite{Bright}. We will use the stronger counting version \eqref{lattice:count}.

\subsection{Dyadic congruences and prime lattices}
For a nonzero finitely supported integer vector $z$ indexed by odd primes, put
\begin{align*}
 M_-(z)&=\prod_{z_p<0}p^{-z_p},& M_+(z)&=\prod_{z_p>0}p^{z_p},\\
 h_z&=\log\max\{M_-(z),M_+(z)\},& P(z)&=\rad(M_-(z)M_+(z)).
\end{align*}
The two coprime odd integers $M_-(z),M_+(z)$ are distinct. Their difference in absolute value is even, and these three integers form a primitive triple with total $\max(M_-(z),M_+(z))$. After arranging the two summands in increasing order we obtain a triple in our counting convention. Conversely, its odd entries determine $z$ up to sign. This is the only multiplicity in passing from nonzero vectors to triples.

Given an integer $\ell\ge1$, suppose $\prod_p p^{z_p}\equiv1\pmod{2^\ell}$, with negative exponents interpreted in the multiplicative group of units. Then $2^\ell\mid |M_-(z)-M_+(z)|$. Writing the difference as $2^\ell b$ with $b\ge1$, its radical is at most $2b=|M_-(z)-M_+(z)|/2^{\ell-1}$. Thus
\begin{equation}\label{eq:dyad}
\begin{aligned}
 \rad\big(M_-(z)M_+(z)|M_-(z)-M_+(z)|\big)
 &\le P(z)\,\frac{|M_-(z)-M_+(z)|}{2^{\ell-1}}\\
 &<\exp\big(h_z+\log P(z)-(\ell-1)\log2\big).
\end{aligned}
\end{equation}
Thus $\mathfrak d>(\ell-1)\log 2-\log P(z)$, which ensures a triple counted by $G_0(H,D)$ when $h_z\le H$ and the latter lower bound is at least $D$. It ensures a triple counted by $F(t;d)$ when
\begin{equation}\label{eq:dyadtest}
 (\ell-1)\log 2\ge\log P(z)+h_z/(t+1)+d\nu.
\end{equation}
We refer to relations satisfying \eqref{eq:dyadtest} and the congruence as dyadically certified. No assertion about a triple whose radical happens to be small for another reason is needed.

\begin{lemma}\label{lem:prime-lattice}
Let $S$ be a set of $k$ distinct odd primes, $P_S=\prod_{p\in S}p$. Given $H>0$, $D\ge0$, let $\ell$ be the least integer with $2^{\ell-1}\ge P_S e^D$. The number of vectors $z\in\Z^S$, including zero, with $h_z\le H$ and $\prod_{p\in S} p^{z_p}\equiv1\pmod{2^\ell}$ is at least
\begin{equation}\label{eq:prime-lattice}
 \frac{(KH)^{k+1}}{(k+1)!\,2B_{\rm aux} P_S e^D\prod_{p\in S}\log p},\qquad B_{\rm aux}>2H,
\end{equation}
for every sufficiently large $k$ (with an absolute threshold). Here $h_0=0$.
\end{lemma}
\begin{proof}
The congruence kernel is a sublattice of $\Z^S$ of index at most $2^{\ell-1}$, the order of the group of units modulo $2^\ell$. As in Bright's construction \cite[Section 2.4]{Bright}, embed this lattice into a full-rank lattice in dimension $k+1$ by adjoining an extra direction. Explicitly, with $w_p=\log p$, consider the vectors
\[
 \left((w_p z_p)_{p\in S},\ \sum_{p\in S}w_p z_p+B_{\rm aux}j\right),\qquad j\in\Z,
\]
where $z$ runs over the kernel. The diagonal weighting has determinant $\prod w_p$ and adjoining the final direction multiplies the determinant by $B_{\rm aux}$. Indeed a basis of the congruence kernel together with the last-axis vector gives a block triangular basis matrix. By minimality of $\ell$, $2^{\ell-1}<2P_S e^D$. Thus the determinant is at most $B_{\rm aux}2^{\ell-1}\prod w_p<2B_{\rm aux}P_S e^D\prod w_p$. A vector in the $\ell_1$ ball of radius $2H$ necessarily has $j=0$, since $\sum_p|w_pz_p|+|\sum_p w_pz_p+B_{\rm aux}j|\ge|B_{\rm aux}j|$, by the triangle inequality. For $j=0$ the norm is
\[
 \sum_p |w_pz_p|+\left|\sum_p w_pz_p\right|=2\max\left(\log M_-(z),\log M_+(z)\right)=2h_z.
\]
Therefore the lattice vector count in Lemma~\ref{lem:lattice} is exactly a count of the required vectors in $\Z^S$. This proves \eqref{eq:prime-lattice}.
\end{proof}

\subsection{Proof of the height and defect estimate}
\begin{proof}[Proof of Theorem~\ref{extreme}]
Take $S$ to consist of the first $k$ odd primes and choose $B_{\rm aux}=3H$. Each nonzero vector counted by Lemma~\ref{lem:prime-lattice} yields a triple with $h\le H$, $\mathfrak d>D$, by \eqref{eq:dyad}, since $P(z)\le P_S$. Counting opposite signs together, $1+2G_0(H,D)$ is at least the expression in \eqref{eq:prime-lattice}.

By the prime number theorem, the $j$th prime satisfies $p_j\sim j\log j$. Summing its logarithm, and then the logarithm of its logarithm, yields
\[
 \log P_S=k(\log k+\log\log k-1+o(1)),\quad
 \sum_{p\in S}\log\log p=k(\log\log k+o(1)).
\]
Indeed $\sum_{j\le k}\log j=k\log k-k+o(k)$ and $\sum_{2\le j\le k}\log\log j=k\log\log k+o(k)$. Omitting the prime $2$ changes neither asymptotic. Choose $k=k(H)$ with $k\log k\sim\sqrt{KH}$, so $k\sim 2\sqrt{KH}/\log H$. By Stirling's formula the logarithm of \eqref{eq:prime-lattice} is
\begin{align*}
 k\log\left(\frac{Ke^2H}{(k\log k)^2}\right)-D+o(k)
 &=2k-D+o(k)\\
 &=(4\sqrt K-o(1))\frac{\sqrt H}{\log H}-D.
\end{align*}
The error is independent of $D$. This proves \eqref{main:height}. Taking $D=0$ gives \eqref{main:N}, since $\log(1+2G_0(H,0))$ tends to infinity.

For $0<C<C_*$ take $C'$ strictly between them and put $D=C'\sqrt H/\log H$. Then the count tends to infinity as $H\to\infty$. The function $\sqrt H/\log H$ is eventually increasing, so every such triple with sufficiently large $h$ satisfies $\mathfrak d>C\sqrt h/\log h$. As only finitely many triples have bounded $h$, \eqref{main:extreme} holds infinitely often. This completes the proof.
\end{proof}

\begin{cor}[A single-support quality bound]\label{cor:single}
For each fixed $0\le d<1$,
\[
 \liminf_{t\to\infty}\frac{\log F(t;d)}{KT_t}\ge1-d.
\]
In particular the lower half of Conjecture~\ref{conj:C1} follows already from the height estimate.
\end{cor}
\begin{proof}
Fix $\alpha>0$, take $H=\alpha t^2/(\log t)^2$ and $D=H/(t+1)+dK T_t$. A triple counted by $G_0(H,D)$ is counted by $F(t;d)$. Since $\sqrt H/\log H\sim(\sqrt\alpha/2)T_t$, Theorem~\ref{extreme} gives
\[
 \log(1+2F(t;d))\ge (2\sqrt{K\alpha}-\alpha-dK-o(1))T_t.
\]
Choose $\alpha=K$, which maximizes the coefficient and makes it positive for $d<1$. The additive and multiplicative constants inside the logarithm have no effect on the limit. The stronger coefficient $\Psi(d)$ in Theorem~\ref{thm:many} requires the multiple-support argument below.
\end{proof}

\section{Counting distinct relations across prime supports}\label{sec:many}
For a fixed height, Theorem~\ref{extreme} uses one set of primes. We now vary that set. A vector with many zero coordinates may appear in many of the resulting lattices. Those zeros also reduce the radical, leaving room to add several vectors while still meeting the quality threshold. The next projection lemma will allow us to recover the individual summands from suitably chosen sums.

Throughout this section $t\to\infty$, and we use the real scale $\nu=Kt/(\log t)^2$, $P_0=\nu\log t$ and the defect parameter $d\ge0$ introduced in Section~1. Symbols for lattice dimensions and sumset coordinates in this section are integers even when $\nu$ is not.
\subsection{A projection lemma for sums of lattice vectors}
Write \(mA=A+\cdots+A\) for the set of \(m\)-fold sums, allowing repetitions. For \(I\subseteq\{1,\ldots,k\}\) let \(\pi_I\) retain the indicated coordinates.
\begin{lemma}\label{lem:compress}
If \(A\subset\Z^k\) is finite and nonempty and \(m\ge2\), put \(r=\lfloor\log|mA|/\log(m+1)\rfloor\). Then
\[
 |A|\le \sum_{\substack{I\subseteq\{1,\ldots,k\}\\ |I|\le r}}|\pi_I A|.
\]
\end{lemma}
\begin{proof}
We adapt the coordinate compression used by Green and Tao in the proof of \cite[Lemma~2.8]{GT}. In direction \(i\) replace each nonempty fibre of size \(b\) by \(\{0,\ldots,b-1\}\) along that coordinate. This preserves cardinality. A projection omitting \(i\) is unchanged. A projection retaining \(i\) has, over each choice of the other retained coordinates, a union of initial intervals of size equal to the largest original fibre size there. It cannot grow.

For a fixed transverse coordinate in \(mA\), each decomposition into \(m\) transverse coordinates with nonempty fibres gives a sum of subsets of \(\Z\). If their sizes are \(b_j\), the sum has size at least \(1+\sum_j(b_j-1)\), by ordering the integers. After compression each such sum is an initial interval of exactly that length. Their union has the largest of these lengths. Thus compression does not increase \(|mA|\). Earlier downward closure in a different coordinate persists because the corresponding nested fibres have nonincreasing sizes.

After all \(k\) operations the resulting set \(A'\) is downward closed in \(\Z_{\ge0}^k\). A point with \(l\) positive coordinates forces a binary cube of dimension \(l\) inside \(A'\), so \((m+1)^l\le |mA'|\le|mA|\). Group the points of \(A'\) by their exact supports \(I\). Projection to \(I\) is injective within each group. Apply the projection bound to each \(I\).
\end{proof}

\subsection{Counting distinct relations}
Fix finitely many disjoint intervals \((l_i,r_i]\) with \(0<l_i<r_i<\infty\). Block \(i\) contains the odd primes with \(p/P_0\in(l_i,r_i]\). Write \(N_i\) for its size. Choose \(k_i=\lfloor f_i N_i\rfloor\) primes from each block, with fixed \(0<f_i<1\), and let \(\mathcal S\) be the family of all resulting sets. Put \(k=\sum_i k_i\). By the prime number theorem and Stirling's formula,
\[
 N_i\sim (r_i-l_i)\nu,\quad k\sim a_0 \nu,\quad
 \log|\mathcal S|=(E+o(1))\nu,
\]
where \(a_0=\sum_i f_i(r_i-l_i)\), \(E=\sum_i (r_i-l_i)\mathsf H_{\rm bin}(f_i)\) and \(\mathsf H_{\rm bin}(u)=-u\log u-(1-u)\log(1-u)\), with \(0\log 0=0\).

Set \(H=k(t+1)\). For \(S\in\mathcal S\) write \(P_S=\prod_{p\in S}p\) and choose \(\ell_S\) to be the least integer with \(2^{\ell_S-1}\ge P_S e^{k+d\nu}\). Denote by \(V_S\) the set of nonzero vectors supported in \(S\) with \(h_z\le H\) and
\(\prod p^{z_p}\equiv1\bmod 2^{\ell_S}\).
Use the same coordinate space, indexed by the union of the blocks, for all the sets.

\begin{lemma}[Radical savings under addition]\label{lem:savings}
Fix an integer $b_0\ge1$ and a real $\alpha>0$. For all sufficiently large $t$, any nonzero sum $z$ of at most $b_0$ vectors from the sets $V_S$ qualifies for $F(t;d)$, provided $|\operatorname{supp}(z)|\le k-\alpha\nu$. Moreover $h_z\le b_0H$ and all its primes lie in the prescribed blocks.
\end{lemma}
\begin{proof}
The height $h_z$ is the maximum of the positive and negative logarithmic coordinate sums, so it is subadditive. Products of dyadic congruences survive at the least of their levels. Since the admissible primes lie in fixed blocks scaled by $P_0$, uniformly $\log p=\log P_0+O(1)$. Thus, using $\ell_S$ as defined above,
\[
 \min_S(\ell_S-1)\log2\ge k\log P_0-O(\nu),\qquad
 \log P(z)\le(k-\alpha\nu)\log P_0+O(\nu).
\]
The difference is at least $\alpha\nu\log P_0-O(\nu)$, which exceeds $b_0k+d\nu\ge h_z/(t+1)+d\nu$ for sufficiently large $t$. This uses the fact that $b_0,\alpha$ are fixed before taking the limit and $\log P_0\to\infty$. The dyadic test \eqref{eq:dyadtest} proves the assertion.
\end{proof}

\begin{lemma}[Counting across prime sets]\label{lem:mix}
Suppose that \(|V_S|\ge e^{\sigma \nu}\) for every \(S\in\mathcal S\), with \(\sigma>0\) fixed and \(t\) sufficiently large. For every fixed \(\epsilon>0\) there exists \(C\) such that at least \(\exp((E+\sigma-\epsilon)\nu)\) distinct dyadically certified triples for \(F(t;d)\) come from the blocks with \(h\le C\nu t\).
\end{lemma}

\begin{proof}
We first separate vectors that use almost every allowed prime from those that omit many primes. In the first case we can bound the number of times a vector occurs directly. In the second case we will use the common zeros to construct distinct sums.

\smallskip\noindent\emph{Choice of parameters.}
We may decrease $\epsilon$ so that $0<\epsilon<\min(\sigma,E)$. Choose $A_{\max}>1$ so that the blocks contain at most $A_{\max}\nu$ primes in total. All constants below are independent of $t$. When passing from signed vectors to triples we identify opposite vectors. The binomial entropy bound allows us to choose thresholds $\eta_{\rm miss},\eta_{\rm nb}>0$ for missing primes and neighbourhood sizes such that, for large $\nu$,
\[
 \sum_{j\le\eta_{\rm miss} \nu}\binom{\lceil A_{\max}\nu\rceil}{j}\le e^{\epsilon \nu/5},\qquad
 \sum_{j\le\eta_{\rm nb} \nu}\binom{\lceil A_{\max}\nu\rceil}{j}\le e^{\epsilon \nu/5}.
\]
Choose $0<\delta<\min(\eta_{\rm miss},a_0/2)$ with $\binom{k}{\lfloor\delta \nu\rfloor}\le e^{\sigma \nu/8}$. Choose an integer $L$ with $L\sigma/2>E+\sigma+1$, then an integer $J_0\ge 4A_{\max}L/\delta$, and put $\gamma=\delta/(4\binom{J_0}{L})$. Choose $\xi>0$ so small that
\[
 2J_0\xi<\eta_{\rm nb},\quad J_0\xi<\delta/4,\quad
 J_0^2\xi<\gamma/2,\quad
 \sum_{j\le\xi \nu}\binom{k}{j}\le e^{\sigma \nu/8}.
\]
Also require $2J_0\xi \nu<N_i-k_i$ in each block for all large $t$, possible because each block has a fixed positive fraction of unused primes. Finally choose an integer $m\ge2$ with $(E+\sigma+2)/\log(m+1)<\xi$ and let $C=2A_{\max}\max(m,L)$. For $t\ge1$ we have $C\nu t\ge\max(m,L)H$.

Suppose, for a contradiction, that for arbitrarily large $t$ the blocks yield fewer than $\exp((E+\sigma-\epsilon)\nu)$ distinct dyadically certified triples with $h\le C\nu t$.

\smallskip\noindent\emph{A neighbourhood with many zero coordinates.}
Call a vector dense in $S$ if it misses at most $\eta_{\rm miss}\nu$ of the $k$ primes of $S$. A fixed dense vector can occur densely in at most $e^{\epsilon\nu/5}$ sets $S$, because its support is fixed and one completes it by at most $\eta_{\rm miss}\nu$ primes from the union of the blocks. Call $S$ rich if it contains at least $e^{(\sigma-\epsilon/2)\nu}$ dense vectors in $V_S$.
Every vector of $V_S$ qualifies by the dyadic test, since $h_z/(t+1)\le k$ and $P(z)\mid P_S$. Under the contradiction hypothesis the total number of distinct such signed vectors is less than $2e^{(E+\sigma-\epsilon)\nu}$. Consequently the number of dense incidences $(S,z)$ is at most $2e^{(E+\sigma-4\epsilon/5)\nu}$. Dividing by the richness threshold shows that the number of rich sets is at most
\[
 2e^{(E+\sigma-4\epsilon/5)\nu-(\sigma-\epsilon/2)\nu}
 =2e^{(E-3\epsilon/10)\nu}.
\]
The number of sets at symmetric difference at most $\eta_{\rm nb}\nu$ from any given set is at most $e^{\epsilon\nu/5}$. Therefore the union of all such neighbourhoods of rich sets has size at most $2e^{(E-\epsilon/10)\nu}$. This is strictly smaller than $|\mathcal S|=e^{(E+o(1))\nu}$ for sufficiently large $t$. Choose $S_0$ outside this union.

No $S$ within $\eta_{\rm nb}\nu$ of $S_0$ is rich. Each such $S$ has at least $e^{\sigma\nu}-e^{(\sigma-\epsilon/2)\nu}\ge e^{\sigma\nu}/2$ vectors missing more than $\eta_{\rm miss}\nu$ coordinates. For each such vector select a subset of $\lfloor\delta\nu\rfloor$ missing primes in $S$. There are at most $\binom{k}{\lfloor\delta\nu\rfloor}\le e^{\sigma\nu/8}$ choices by the choice of $\delta$. Some choice is shared by at least $e^{3\sigma\nu/4}$ vectors for sufficiently large $t$. Write $A_S$ for this subfamily with a common zero set.

\smallskip\noindent\emph{Recovering many vectors from few coordinates.}
Every nonzero element of \(mA_S\) qualifies by Lemma~\ref{lem:savings} with \(\alpha=\delta/2\). Thus
\[
 |mA_S|\le1+2e^{(E+\sigma-\epsilon)\nu}\le e^{(E+\sigma+2)\nu}.
\]
Apply Lemma \ref{lem:compress} in the \(k\) coordinates of \(S\). The lemma bounds $|A_S|$ by the sum of at most $e^{\sigma\nu/8}$ projection cardinalities, because the allowed projection dimension is less than $\xi\nu$ by the choice of $m$. Therefore there is a set \(I_S\subset S\), \(|I_S|\le\xi \nu\), on which the projection of \(A_S\) has at least \(e^{\sigma \nu/2}\) values. Retain one vector per value, forming \(B_S\). The common zeros of \(A_S\) persist in \(B_S\).

\smallskip\noindent\emph{Combining the sets.}
Choose \(S_1=S_0,S_2,\ldots,S_{J_0}\) successively. At step \(j\), start afresh from \(S_0\) and replace every prime in \(\bigcup_{i<j}I_{S_i}\) that belongs to \(S_0\) by a prime outside \(S_0\) in the same block, avoiding the entire union. In each block at most $J_0\xi\nu$ replacements are needed and at most $J_0\xi\nu$ primes outside $S_0$ are forbidden. The inequality $N_i-k_i>2J_0\xi\nu$ therefore ensures that the replacements can all be made. There are at most \(J_0\xi \nu\) replacements, so each \(S_j\) lies in the required neighbourhood, and \(S_j\cap I_{S_i}=\varnothing\) for every \(i<j\).

Each \(B_{S_j}\) has a common zero set inside \(S_0\) of size at least \(\delta \nu/2\). At least \(\delta \nu/4\) elements of \(S_0\) lie in at least \(J_0\delta/(4A_{\max})\) of these zero sets. Indeed, elements with lower incidence contribute at most \(J_0\delta \nu/4\) of the at least \(J_0\delta \nu/2\) incidences. Each prime contributes at most $J_0$ incidences, proving the assertion.
 As the threshold is at least $L$, each such prime lies in the common zero set of at least one $L$-subset of indices. There are $\binom{J_0}{L}$ such subsets, hence one has at least $\gamma\nu$ common zeros by averaging. Across those indices at most \(J_0^2\xi \nu\) primes outside \(S_0\) were introduced. Their combined support has size at most \(k-\gamma \nu/2\).

Now add one retained vector from each of these \(L\) sets. We can reconstruct the summands in order. Project the sum onto the coordinates chosen for the earliest index. All later summands vanish there, and the projection identifies the first summand uniquely. Subtract it and repeat. This gives at least \(e^{L\sigma \nu/2}\) distinct vectors. All except possibly zero qualify by Lemma~\ref{lem:savings} with \(\alpha=\gamma/2\). Even after identifying opposite signs, this contradicts the count at the chosen cap.
\end{proof}

\subsection{Optimizing the prime choices}
For a compactly supported step function \(f\) on \((0,\infty)\) with values in \([0,1]\), set
\[
 E(f)=\int_0^\infty\mathsf H_{\rm bin}(f(x))\,\dd x,\qquad
 I(f)=-\int_0^\infty f(x)\log x\,\dd x.
\]
We first prove
\begin{equation}\label{eq:entropyF}
 \liminf_{t\to\infty}\frac{\log F(t;d)}\nu\ge E(f)+I(f)-d
 \qquad\text{if } I(f)>d .
\end{equation}
The primes used can be restricted to the blocks supporting \(f\). To prove this, ignore blocks with \(f=0\), and approximate any value \(1\) from below. Subdivide the remaining blocks so the oscillation of \(\log x\) in each is arbitrarily small. Keep \(f_i\) as the proportions in these blocks. For each \(S\), use Lemma~\ref{lem:prime-lattice} with \(B_{\rm aux}=3H\) and \(D=k+d\nu\). The estimate including zero is
\[
 1+|V_S|\ge\frac{(KH)^{k+1}}
 {(k+1)!\,2B_{\rm aux} P_S e^{k+d\nu}\prod_{p\in S}\log p}.
\]
Since \(H=k(t+1)\), Stirling's formula gives, uniformly in \(S\),
\begin{align*}
 \log(1+|V_S|)
 &\ge \sum_{p\in S}\log\frac{Kt}{p\log p}-d\nu+o(\nu)\\
 &= -\sum_{p\in S}\log(p/P_0)-d\nu+o(\nu).
\end{align*}
The term $+k$ in Stirling’s formula cancels the congruence cost $-k$. In the second line, \(\log p\sim\log t\) on all fixed blocks. By refinement the lower sum divided by \(\nu\) is as close to \(I(f)-d\) as desired. Thus any fixed \(0<\sigma<I(f)-d\) is admissible in Lemma \ref{lem:mix} with sufficiently fine blocks. Taking the losses arbitrarily small proves \eqref{eq:entropyF}, with the finite restrictions in Theorem \ref{thm:many} for each fixed loss.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:many}]
For \(\beta>1\), pointwise maximization gives
\[
 \mathsf H_{\rm bin}(u)-\beta u\log x\le \log(1+x^{-\beta}),\qquad
 u_\beta(x)=\frac1{1+x^\beta}
\]
with equality at \(u_\beta\). Integration by parts followed by Euler's beta integral gives
\[
 \int_0^\infty\log(1+x^{-\beta})\,\dd x
 =\beta\int_0^\infty\frac{\dd x}{1+x^\beta}
 =J_*(\beta).
\]
Differentiation under the integral gives \(I(u_\beta)=J_*'(\beta)\), strictly increasing since the second derivative integrates \(u_\beta(1-u_\beta)(\log x)^2\). These integrals are dominated locally in \(\beta>1\) by integrable powers and logarithms. Explicitly $J_*'(\beta)=\pi^2\cos(\pi/\beta)/(\beta^2\sin^2(\pi/\beta))$, which is zero at $\beta=2$ and tends to $1$ as $\beta\to\infty$.

For \(I(f)\ge d\) and \(\beta\ge2\), \(E(f)+I(f)-d\le J_*(\beta)-\beta d\). The minimizing \(\beta_d\) satisfies \(J_*'(\beta_d)=d\). To satisfy the strict constraint in \eqref{eq:entropyF} choose \(\beta>\beta_d\), truncate \(u_\beta\) to a compact interval inside \((0,\infty)\), and approximate there by step functions. The two integrals converge and \(I>d\) persists for sufficiently good approximations. Let \(\beta\downarrow\beta_d\). The value tends to \(J_*(\beta_d)-\beta_d d\), which equals \(E(u_{\beta_d})>0\). In particular \(J_*(2)=\pi\). All approximations can be fixed in advance for a given loss.
\end{proof}

\begin{cor}\label{cor:restricted}
There exists an absolute constant $C>0$ such that the count $F_C(t)$ of triples in $F(t)$ with $h\le C\nu t$ and both odd entries supported on primes at most $CP_0$ satisfies $\log F_C(t)=t^{1+o(1)}$ unconditionally.
\end{cor}
\begin{proof}
Choose a fixed loss smaller than $\pi$ in Theorem~\ref{thm:many} at $d=0$. This gives the lower bound. For the upper bound a triple is determined by its coprime odd entries up to at most two choices (the even entry is their sum or their positive difference). An integer exponent vector up to sign determines the unordered pair of coprime odd entries. A vector coordinate has absolute value at most $C\nu t/\log 3$, while the number of eligible primes is $O(\nu)$ by the prime number theorem. Hence the number of vectors is at most $(1+2C\nu t/\log 3)^{O(\nu)}$. Its logarithm is $O(\nu\log t)=O(t/\log t)$, which proves the assertion. This finite, restricted count is different from the unrestricted one in Conjecture~\ref{conj:C1}.
\end{proof}

\subsection{Optimality and limitations of the numerical counting budget}\label{sec:budget}
How much can we gain by optimizing the determinant bound separately for every prime set? We call the sum of the optimized estimates exceeding one the \emph{numerical budget}. We will show that its leading logarithmic exponent is exactly $\Psi(d)$. To make this statement precise, fix $d\in[0,1)$ and an integer $k_0\ge2$ sufficiently large for Lemma~\ref{lem:prime-lattice}. For a finite set $S$ of $k\ge k_0$ odd primes, apply that lemma with $B_{\rm aux}=3H$ and $D=H/(t+1)+d\nu$. The resulting numerical lower bound including zero is
\[
 L_S(H,t,d)=\frac{(KH)^{k+1}}
 {6H(k+1)!P_S e^{H/(t+1)+d\nu}\prod_{p\in S}\log p}.
\]
This expression is maximized at $H=k(t+1)$. Writing $w_p=K(t+1)/(p\log p)$ and $c_k=(K/6)k^ke^{-k}/(k+1)!$, we obtain
\begin{equation}\label{eq:budget-opt}
 L_S^*:=\max_{H>0}L_S(H,t,d)=c_k e^{-d\nu}\prod_{p\in S}w_p.
\end{equation}
Enlarge the fixed $k_0$ if necessary so that $0<c_k<1$ for $k\ge k_0$. Stirling's formula gives $\log c_k=O(\log(k+1))$. Define the direct numerical budget by
\[
 \mathcal B(t,d)=\sum_{\substack{S\text{ finite},\ |S|\ge k_0\\L_S^*>1}}L_S^*.
\]
The restriction $L_S^*>1$ is the condition under which the numerical bound guarantees a nonzero vector. This sum is not a count of distinct triples, nor is it an upper estimate for the actual number of vectors.

There is also a version using the exact congruence index. For $\ell$ chosen as in Lemma~\ref{lem:prime-lattice} with the above $D$, let $I(S,2^\ell)$ be the order of the subgroup generated by $S$ in $(\Z/2^\ell\Z)^\times$. Replace $2P_S e^D$ in $L_S(H,t,d)$ by $I(S,2^\ell)$ to obtain $L_S^{\rm ex}(H,t,d)$. Define $L_S^{{\rm ex},*}=\sup_{H>0}L_S^{\rm ex}(H,t,d)$ and define $\mathcal B_{\rm ex}$ by the same sum and threshold with these expressions.

\begin{theorem}[Sharp numerical-budget asymptotic]\label{thm:budget}
For each fixed $0\le d<1$,
\[
 \lim_{t\to\infty}\frac{\log\mathcal B(t,d)}{\nu}
 =\lim_{t\to\infty}\frac{\log\mathcal B_{\rm ex}(t,d)}{\nu}=\Psi(d).
\]
In particular, at $d=0$ the leading logarithmic budget is $\pi Kt/(\log t)^2$, matching the lower exponent for distinct triples in Theorem~\ref{thm:many}.
\end{theorem}
\begin{proof}
For fixed $\beta>1$, the prime number theorem gives
\begin{equation}\label{eq:budget-pnt}
 \frac1\nu\log Z_t(\beta)\longrightarrow J_*(\beta),
 \qquad Z_t(\beta)=\prod_{p\ \mathrm{odd}}(1+w_p^\beta).
\end{equation}
Indeed, on a fixed compact subinterval of $p/P_0\in(0,\infty)$, $w_p=(1+o(1))/(p/P_0)$ uniformly and $P_0/\log P_0\sim\nu$. The normalized sum of logarithms converges there to the integral of $\log(1+x^{-\beta})$. For the tails, primes $p\le\sqrt{P_0}$ contribute $O_\beta(\sqrt{P_0}\log t)=o(\nu)$. Between $\sqrt{P_0}$ and $aP_0$ with $0<a<1$, dyadic subdivision and the prime number theorem bound the normalized contribution by $O_\beta(a(1+|\log a|))$. Above $bP_0$, $b>2$, the bound $w_p\ll P_0/p$ and the same subdivision give $O_\beta(b^{1-\beta})$. Letting $a\downarrow0$ and $b\to\infty$ proves \eqref{eq:budget-pnt} by the integral evaluated in Section~4.3.

For $\beta\ge2$, each qualifying term in \eqref{eq:budget-opt} satisfies $L_S^*\le(L_S^*)^\beta\le e^{-\beta d\nu}\prod_{p\in S}w_p^\beta$. Summing over all finite supports gives
\[
 \mathcal B(t,d)\le e^{-\beta d\nu}Z_t(\beta).
\]
Thus the upper normalized logarithm is at most $\Psi(d)$ by minimizing over $\beta\ge2$.

For the matching lower bound, take any step function $f$ in Section~4.3 with $I(f)>d$. After refining its blocks, the expression \eqref{eq:budget-opt} itself satisfies $\log L_S^*\ge(I(f)-d-\epsilon+o(1))\nu$ uniformly on the selected family, with $\epsilon>0$ arbitrarily small. This is the Stirling calculation preceding the proof of Theorem~\ref{thm:many}; here $k\asymp\nu$. If $\epsilon<I(f)-d$, all such supports qualify, and their number is $\exp((E(f)+o(1))\nu)$. Hence the lower normalized logarithm is at least $E(f)+I(f)-d$ after taking arbitrarily small losses. The approximation by $u_\beta$ already used in Section~4.3 shows that the supremum of these values is $\Psi(d)$.

It remains to consider exact indices. For every odd prime $p$ and $\ell\ge1$,
\[
 \operatorname{ord}_{2^\ell}(p)\ge\frac{2^\ell}{p+1}.
\]
The order is a power $2^j$. If $j=0$ this follows from $2^\ell\mid p-1$. Otherwise repeated squaring gives $v_2(p^{2^j}-1)=v_2(p^2-1)+j-1$ and $v_2(p^2-1)-1=\max(v_2(p-1),v_2(p+1))\le\log_2(p+1)$, proving the bound. Taking $p_*=\min S$ and using $2^{\ell-1}\ge P_S e^D$ gives
\[
 L_S(H,t,d)\le L_S^{\rm ex}(H,t,d)\le(p_*+1)L_S(H,t,d).
\]
These bounds persist after optimization. If $p_*>t^3$, then $w_p\ll t/p_*<1$ for all selected primes. Since $k\ge2$, $(p_*+1)L_S^*\ll t^2/p_*<1$ for sufficiently large $t$. Consequently every qualifying support in the exact-index budget has $p_*\le t^3$. For fixed $\beta\ge2$, the previous upper argument now gives
\[
 \mathcal B(t,d)\le\mathcal B_{\rm ex}(t,d)
 \le(t^3+1)^\beta e^{-\beta d\nu}Z_t(\beta).
\]
The polynomial prefactor contributes $o(\nu)$ to the logarithm. Minimizing proves the second asymptotic.
\end{proof}

The theorem says that neither optimizing the original numerical formula over every prime support and height, nor replacing the crude dyadic index by its exact value, reaches the larger scale $t/\log t$. It does not exclude other ways of extracting actual relations, and does not limit the full count $F(t)$. 

For any fixed improvement of the packing constant the same calculation still has scale $t/(\log t)^2$. In fact a maximal $2$-separated configuration on a sufficiently large flat torus gives a periodic packing of unit $\ell_1$ balls whose doubled balls cover the torus, so $\Delta_1(n)\ge2^{-n}$. A constant $K$ derived as in Lemma~\ref{lem:lattice} from an exponential density bound of root $2/K$ therefore cannot exceed $4$. Even this limiting value would give only $4\pi$ as the numerical-budget coefficient at $d=0$.

\begin{remark}[A limitation of the certified small-prime family]
Corollary~\ref{cor:restricted} concerns all quality hits under its restrictions, not just those satisfying the sufficient dyadic test. There is a stronger conditional restriction on the latter family. 

For fixed $C$, let $F_C^{\rm dyad}(t)$ count these certified triples with odd total and $h\le C\nu t$, using primes at most $CP_0$ and the test \eqref{eq:dyadtest} at $d=0$. If C1 below holds, then $\log(1+F_C^{\rm dyad}(t))=o(t/\log t)$. Indeed, let $N=O_C(\nu)$ be the pool size. Group signed vectors by exact support $S$ and by intervals $[D,2D)$ for their positive margin $(v_2(|M_+-M_-|)-1)\log2-\log P_S$. Certification bounds the margin below by $\log3/(t+1)$. The height cap bounds it above by $C\nu t$. There are $O_C(\log t)$ such intervals.

All members of one group lie in a common congruence lattice $\Lambda\subseteq\Z^S$ whose level guarantees at least margin $D$. For $0<u\le t$ and $m=\lceil4(t+1)/(u+1)\rceil$, partition the group into cosets of $m\Lambda$. Subtracting a representative and dividing by $m$ gives an injective map within each coset into $\Lambda$, with height at most $4D(t+1)/m\le D(u+1)$ by subadditivity. Every nonzero image is certified at $u$ since its support is contained in $S$. Thus there are at most $1+2F(u)$ images per coset, and $m^{|S|}$ cosets. Summation over supports bounds the number by $O_C(\log t)(1+m)^N(1+2F(u))$.

Under C1 take $u=t^\theta$ for fixed $0<\theta<1$ and then let $\theta\uparrow1$. Under C2 the same bound at $u=t/\log t$ even gives $\log(1+F_C^{\rm dyad}(t))=O_C(t\log\log t/(\log t)^2)$. These implications do not apply to arbitrary triples in $F_C(t)$ and make no unconditional claim about an upper bound on the unrestricted $F(t)$.
\end{remark}

\section{Two open problems for the quality count}\label{sec:conj}
The function $F(t)$ is nondecreasing in $t$, and its finiteness for all positive $t$ is the usual qualitative $abc$ statement. That statement contains no prescribed rate for the growth of $F(t)$ as its quality threshold approaches one. We propose the following two asymptotic problems in the normalization \eqref{def:F}.
\begin{conjecture}[C1]\label{conj:C1}
As $t\to\infty$, $F(t)$ is finite and
\[
 \log F(t)=t^{1+o(1)}.
\]
Equivalently, $\log\log F(t)/\log t\to1$.
\end{conjecture}
\begin{conjecture}[C2]\label{conj:C2}
As $t\to\infty$, $F(t)$ is finite and
\[
 \log F(t)\sim\frac{6t}{\log t}.
\]
\end{conjecture}
These conjectures concern the unrestricted count, with no restriction on height or prime support. C2 implies C1. Both imply the qualitative $abc$ conjecture by monotonicity of $F$. From Corollary~\ref{cor:single} (also from the stronger Theorem~\ref{thm:many}) we obtain unconditionally the lower half of C1, in the precise form
\[
 F(t)\ge \exp(t^{1-\varepsilon})\quad\text{for every fixed }\varepsilon>0
 \quad\text{and all sufficiently large }t.
\]
The open half is to show that $F(t)\le\exp(t^{1+\varepsilon})$ under the same quantifiers. C2 requires both an upper bound and a lower bound on the larger scale $t/\log t$. Theorem~\ref{thm:many} falls short of that lower scale by a factor of order $\log t$ in $\log F(t)$.

\paragraph{A conditional height cutoff.}
The preprint \cite{OAIabc} claims the following effective inequality. Write $\operatorname{tow}_0(x)=x$ and $\operatorname{tow}_{j+1}(x)=2^{\operatorname{tow}_j(x)}$. For $\epsilon>0$ and $N=1+\lceil1/\epsilon\rceil$, the proposed bound is
\[
 c\le\max\{\operatorname{tow}_6(10^{15}N),R^{1+\epsilon}\}.
\]
Assuming this inequality, take $\epsilon=1/t$. Every triple counted by $F(t)$ satisfies $c>R^{1+1/t}$, so necessarily
\[
 c\le\operatorname{tow}_6\big(10^{15}(1+\lceil t\rceil)\big).
\]
This would imply finiteness for every $t>0$. For rational $t=m/n$ with $m,n$ positive integers, one could in principle enumerate primitive triples up to this cutoff and test $c^m>R^{m+n}$ using integers. The cutoff alone gives neither of the proposed growth rates. None of our theorems depends on the claim in \cite{OAIabc}.

There is an equivalent prime-index formulation. Let $p_n$ be the $n$th prime. The prime number theorem yields $p_n\sim n\log n$, $p_n/\log p_n\sim n$ and $p_{n+1}/p_n\to1$. By monotonicity of $F$, C1 and C2 are respectively equivalent, with finiteness in both cases, to
\[
 \log F(p_n)=n^{1+o(1)},\qquad \log F(p_n)\sim6n .
\]
Meanwhile Theorem~\ref{thm:many} gives
\[
 \log F(p_n)\ge(\pi K-o(1))\frac{n}{\log n}.
\]
Thus the lower half of C2 would require a lower bound for $\log F(p_n)$ of order $n$. Theorem~\ref{thm:many} gives order $n/\log n$.

\subsection{Motivation for the constant six}
\paragraph{A prediction from the distribution of radicals.}
We adapt the heuristic of Robert, Stewart and Tenenbaum \cite[Sections~2--4]{RST} to the counting problem in C2. Their auxiliary function for the distribution of squarefree kernels, written here as $\mathcal F$ to distinguish it from $F$, satisfies
\[
 \log\mathcal F(v)\sim\sqrt{8v/\log v}.
\]
Consider a balanced height interval with $a,b,c\asymp e^h$, where $h\to\infty$ and $0\le D=o(h)$. To illustrate the radical constraint $R\le e^{h-D}$, allocate equal logarithmic shares to the three entries. This gives the individual radical scale and parameter
\[
 Y=e^{(h-D)/3},\qquad v=\log(e^h/Y)=\frac{2h+D}{3}\sim\frac{2h}{3}.
\]
The heuristic assigns each entry a weight of order $Y\mathcal F(v)/e^h$ on the logarithmic scale of interest. Treating the three weights as independent and starting with order $e^{2h}$ pairs gives the model expression
\[
 e^{2h}\left(\frac{Y\mathcal F(v)}{e^h}\right)^3=e^{-D}\mathcal F(v)^3.
\]
We use $v\sim 2h/3$ only in the leading term of the logarithm. Indeed,
$3\log\mathcal F(v)=(4\sqrt3+o(1))\sqrt{h/\log h}$. Thus the predicted logarithmic count in this range is
\begin{equation}\label{heur:rate}
 -D+(4\sqrt3+o(1))\sqrt{h/\log h}.
\end{equation}
For the threshold \eqref{def:F}, take $D=h/(t+1)$. In the range $h=\alpha t^2/\log t$ for fixed $\alpha>0$, \eqref{heur:rate} becomes
\[
 \left(\sqrt{24\alpha}-\alpha+o(1)\right)\frac{t}{\log t}.
\]
The function $\sqrt{24\alpha}-\alpha$ attains its maximum of $6$ at $\alpha=6$. This explains the coefficient in C2. A proof would require a uniform estimate for actual additive triples, together with control of other radical allocations, unbalanced summands and the tails of the height sum. Robert, Stewart and Tenenbaum conjecture a maximal defect. The prediction here concerns the number of triples above a moving threshold.

\paragraph{A local model for one height interval.}
For a primitive triple put $W=\log(abc/R)$. Then $W=\log(ab)+\mathfrak d$, so the quality test is $W>\log(ab)+h/(t+1)$. To model the contribution at a prime $p$, choose a pair uniformly with respect to Haar measure on $\Z_p^2$, conditioned on its entries being coprime at $p$. At most one of $a,b,a+b$ is divisible by $p$. The repeated exponent $J_p=\max\{v_p(abc)-1,0\}$ has probabilities
\[
 \PP(J_p=j)=\frac{3(p-1)}{(p+1)p^{j+1}}\quad(j\ge1),
 \qquad \PP(J_p=0)=1-\frac{3}{p(p+1)}.
\]
The three labels account for the numerator $3$. Declare these experiments independent over primes and write $W_{\rm loc}=\sum_p J_p\log p$.
The sum is almost surely finite since $\sum_p\PP(J_p>0)<\infty$. Its moment, for $0<z<1$, is
\[
 M_{\rm loc}(z)=\E e^{(1-z)W_{\rm loc}}
 =\prod_p\left(1-\frac3{p(p+1)}
       +\frac{3(p-1)}{p(p+1)(p^z-1)}\right).
\]
As $z\downarrow0$, $\log M_{\rm loc}(z)\sim3/(z\log(1/z))$. To see this, put $y=1/z$. Factoring the constant term from each local factor leaves a nonconstant term asymptotic to $3/(p(p^{1/y}-1))$. The primes $p\le y/(\log y)^2$ contribute $O(y/(\log y)^2)$ to the logarithm by the prime number theorem and an $O(\log y)$ bound per prime. Between $y/(\log y)^2$ and $y$, use $p^{1/y}-1\ge(\log p)/y$ and partial summation to get $o(y/\log y)$. 

For $y<p\le y^A$ with fixed $A>1$, the local logarithms are uniformly $(3+o(1))y/(p\log p)$. Their sum is $(3(1-1/A)+o(1))y/\log y$. The larger-prime tail is bounded by $(3/A+o(1))y/\log y$ using the same denominator inequality and partial summation. Let $A\to\infty$.

In a balanced box $a,b,c\asymp e^H$ we have $h=\log c=H+O(1)$ and $\log(ab)=2h+O(1)$. The exact threshold for $W$ is therefore $2H+H/(t+1)+O(1)$. Omitting this bounded shift changes the logarithm of the Markov upper bound by only $O(1)$, since $0<1-z<1$. For the idealized threshold, Markov's inequality multiplied by the area scale of the box gives
\[
 e^{2H}\PP(W_{\rm loc}>2H+H/(t+1))
 \le M_{\rm loc}(z)e^{zH(2+1/(t+1))-H/(t+1)}.
\]
At $z=1/(2t+3)$ the exponent of $e$ on the right vanishes, and $\log M_{\rm loc}(z)\sim6t/\log t$. The factor six thus reflects the three possible entries divisible by each prime and the two free variables in the pair count.

This is an upper estimate for one idealized box. It supplies no matching lower estimate, and the height-independent bound cannot be summed over infinitely many boxes. Even within the model it yields no asymptotic for the unrestricted count. Transferring the estimate to actual triples would also require control of joint divisibility in a range of primes that grows with the height.

\subsection{A weighted formulation of the upper-bound problem}\label{sec:weighted}
One can formulate a sufficient upper-bound problem directly on actual primitive triples, without an independence assumption. Define, with the same ordering and primitivity convention as before,
\[
 S(H)=\sum_{\log c\le H}\frac{c}{R},\qquad
 \mathcal Z(z)=\sum_{a+b=c}\frac{c^{1-z}}{R}\quad(z>0).
\]
The first sum is finite for finite $H$. The second is allowed to be infinite. Every triple counted by $F(t)$ contributes more than one at $z=1/(t+1)$, so
\begin{equation}\label{eq:weighted-F}
 F(t)\le\mathcal Z(1/(t+1)),\qquad
 \mathcal Z(z)=z\int_0^\infty e^{-zH}S(H)\,\dd H.
\end{equation}
The integral identity follows from Tonelli's theorem by integrating the indicator of $H\ge\log c$.

\begin{prop}[Sufficient weighted upper bounds]\label{prop:weighted}
If $\log S(H)\le H^{1/2+o(1)}$ as $H\to\infty$, then C1 holds. If
\begin{equation}\label{eq:weighted-target}
 \log S(H)\le(4\sqrt3+o(1))\sqrt{H/\log H},
\end{equation}
then
\[
 \limsup_{t\to\infty}\frac{\log t}{t}\log F(t)\le6.
\]
\end{prop}
\begin{proof}
Under the weaker hypothesis take any fixed $1/2<\alpha<1$, so $\log S(H)\le H^\alpha$ eventually. In \eqref{eq:weighted-F}, the bound $H^\alpha-zH/2\ll_\alpha z^{-\alpha/(1-\alpha)}$ by optimization shows that the transform is finite and $\log F(t)\ll_\alpha(t+1)^{\alpha/(1-\alpha)}$. Let $\alpha\downarrow1/2$ and use the unconditional lower half of C1.

For the sharper hypothesis put $L=\log(1/z)$, $H_0=1/(z^2L)$ and $X_0=1/(zL)$. At $H=vH_0$ for $v$ in a fixed compact subinterval of $(0,\infty)$, the logarithm of the integrand in \eqref{eq:weighted-F}, excluding the factor $z$, is at most
\[
 (2\sqrt{6v}-v+o(1))X_0.
\]
The maximum coefficient is $6$ at $v=6$. The range $H\le\epsilon H_0$ is bounded using monotonicity and the estimate at $\epsilon H_0$, with fixed $\epsilon$ sufficiently small. For $H\ge A H_0$ with fixed sufficiently large $A$, the decreasing ratio $1/\sqrt{H\log H}$ makes $\log S(H)\le zH/2$. Integrating over the three ranges and noting $\log(zH_0)=o(X_0)$ gives $\log\mathcal Z(z)\le(6+o(1))X_0$. Apply \eqref{eq:weighted-F}.
\end{proof}

The coefficient in \eqref{eq:weighted-target} agrees with the heuristic in \eqref{heur:rate}. The proposition itself concerns sums over actual triples. Its sharper hypothesis would already imply the pointwise bound $\mathfrak d\le(4\sqrt3+o(1))\sqrt{h/\log h}$, since $S(h)$ contains the term $e^{\mathfrak d}$. Conversely, even triples of negative defect contribute to $S(H)$, so a lower bound for $S(H)$ alone would not give the lower half of C2.

Theorem~\ref{thm:many} proves the lower half of C1. Theorem~\ref{thm:budget} explains why optimizing the determinant estimates alone leaves a factor of order $\log t$ between the proved lower bound for $\log F(t)$ and the prediction in C2. Both weighted upper estimates in Proposition~\ref{prop:weighted} remain open.

\section*{Computational reproducibility and acknowledgements}
The numerical refinement in Theorem~\ref{main:packing} is accompanied by two Python 3 implementations of the certificate that use exact rational and integer arithmetic. The analytic proofs do not rely on any unverified numerical optimization. This manuscript and its computational certificates were developed with the assistance of OpenAI's ChatGPT. All the mathematical arguments and computations are presented for independent scrutiny.

\appendix
\section{An explicit orthonormal system and a rational certificate}\label{cert}
The choice of modes below supplies the numerical inequality $\rho_* > 3.91342175$ in Theorem~\ref{thm:packing}. The parameters are specified exactly. Only the finite arithmetic of the certificate is computational. The dependence of the packing and counting bounds on this inequality is analytic.
Let $L_i$ denote the Legendre polynomial with $L_i(1)=1$ and put $x=2s-1$. Apply Gram--Schmidt in the indicated order, normalizing in $L^2(0,1)$, to
\[
 L_i(x)-r_i L_{i+2}(x)\quad(1\le i\le22),\qquad L_{23}(x),\ L_{24}(x).
\]
The shift preserves parity. Read consecutive rows of the following arrays from left to right.
\begin{align*}
10^4(r_1,\ldots,r_{6})&=(344,551,727,891,1050,1206),\\
10^4(r_{7},\ldots,r_{11})&=(1361,1515,1670,1825,1980),\\
10^4(r_{12},\ldots,r_{17})&=(2137,2294,2453,2614,2776,2939),\\
10^4(r_{18},\ldots,r_{22})&=(3105,3273,3443,3615,3791),\\
10^7(u_1,\ldots,u_6)&=(2751940,528520,209143,109522,66514,44306),\\
10^7(u_7,\ldots,u_{12})&=(31444,23372,17995,14245,11533,9512),\\
10^7(u_{13},\ldots,u_{18})&=(7968,6763,5806,5035,4404,3882),\\
10^7(u_{19},\ldots,u_{24})&=(3446,3077,2764,2495,2262,2060).
\end{align*}
The 24 input polynomials are linearly independent by triangularity in the Legendre basis. If an orthogonalized row before normalization is $\sum_i c_i L_i$, its contribution to $\Theta$ is
\[
 \frac{u_j(1-x^2)}{\sum_i c_i^2/(2i+1)}
 \left(\sum_i\frac{c_i L_i'(x)}{i(i+1)}\right)^2 .
\]
This follows by integrating Legendre's differential equation $( (1-x^2)L_i'(x))'=-i(i+1)L_i(x)$: $\int_0^s L_i(2r-1)\,\dd r=-(1-x^2)L_i'(x)/(2i(i+1))$. In particular the 24-mode polynomial $\Theta$ is even in $x$ with rational coefficients. Direct rational bounds give
\[
 \int_0^1\sum_{m=1}^{16}\frac{\Theta(s)^m}{m}\,\dd s>0.16384525,\qquad
 \sum_{j=1}^{24}\KL(u_j)<0.10628692.
\]
The remaining logarithmic terms are nonnegative. Append, in this order, the normalized Legendre modes $\sqrt{2j+1}\,L_j(2s-1)$ for $25\le j\le128$, with $\mu_j=1/(j(j+1))$ and weights $w_j=\mu_j/10$. For each of these modes $\int A_j^2/v=\mu_j$, by integrating Legendre's differential equation and using its squared norm. The added modes are orthogonal to the first 24, and their weights decrease and are all less than $u_{24}$. Hence their joint gain in $\log\rho_*$ is at least $\sum(w_j\mu_j-\KL(w_j))>0.000000978$. 

For a rational verification put $b_j^+=w_j^2/(4(1-w_j^2))$ and $q_j=\lceil\log_2(4/w_j^2)\rceil$. Since $w_j^2/4\le \beta_{\rm sph}(w_j)\le b_j^+$ and $\log(1+b)\le b$, one has $\KL(w_j)\le b_j^+(1+b_j^++0.694q_j)$. The certificate sums these rational bounds. Together with the preceding 24-mode estimates and the rational upper bound $\log(2\rho_0)<2.05755930$, this gives
\[
 \log(\rho_*/\rho_0)>2+0.16384525-0.10628692+0.000000978-2.05755930
 =8\cdot10^{-9}>0.
\]

The bound $8\cdot10^{-9}$ uses rounded inequalities throughout. A second certificate was constructed using direct monomial integration of polynomial primitives, rational Gram matrices for orthogonalization, binary-search directed bounds for $\beta_{\rm sph}$ and logarithm reduction by $3/2$. In the same notation the independent rational comparisons give
\begin{align*}
 \int_0^1\sum_{m=1}^{16}\frac{\Theta(s)^m}{m}\,\dd s&>0.16384525470781514,\\
 \sum_{j=1}^{24}\KL(u_j)&<0.10628691487917300,\\
 \sum_{j=25}^{128}(w_j\mu_j-\KL(w_j))&>0.0000009975200517.
\end{align*}
Here $\Theta$ denotes only the first 24 modes. Together with the same upper bound $\log(2\rho_0)<2.05755930$, these comparisons establish the stronger inequality
\[
 \log(\rho_*/\rho_0)>3.7\cdot10^{-8}.
\]
This lower bound suffices for the stated constants. It uses a finite truncation of the logarithmic series and makes no claim of optimality for the choice of modes.

The first Python implementation of the numerical certificate
uses the Legendre recurrence and squared norms $1/(2i+1)$,
replacing $x^{2j}$ by $1/(2j+1)$ at integration.
It rounds $(1-u^2)^{-1/2}$ upwards on the grid
$10^{-18}\Z$, using an integer square root.
The entropy is increasing in $\beta_{\rm sph}$.
Each logarithm is reduced by powers of two to $1\le x\le2$.
With $z=(x-1)/(x+1)$, the sum of the first 19 terms of
$2\sum_{j\ge0}z^{2j+1}/(2j+1)$ has an error between zero
and $2z^{39}/(39(1-z^2))$.

For the final constants, the implementation uses Machin's
identity for $\pi$ and the factorial series for $e$.
All comparisons use exact rational arithmetic.
In particular, the program verifies the inequalities
$\pi K>9.045697$, $C_*>6.78744$, and
$e/\rho_0<0.694605$, as well as
$\log_2(e/\rho_0)<-0.52573$.
The printed decimal values are provided for convenience only.

A second, independent Python implementation, using SymPy,
verifies the stronger certified margin
$\log(\rho_*/\rho_0)>3.7\cdot10^{-8}$ as well as the
three-mode example. Both implementations require
Python~3.9 or later and must be run with assertions enabled.
They are available from the author upon request.


\clearpage
\begin{thebibliography}{99}
\bibitem{BN} A. Barg and D. Nogin, Spectral approach to linear programming bounds on codes, \emph{Problems of Information Transmission} \textbf{42} (2006), 77--89. \href{https://arxiv.org/abs/cs/0512025}{arXiv:cs/0512025}.
\bibitem{Bright} C. Bright, A new lower bound in the $abc$ conjecture, \emph{Canadian Mathematical Bulletin} \textbf{67} (2024), 369--378. \href{https://doi.org/10.4153/S0008439523000784}{doi:10.4153/S0008439523000784}.
\bibitem{BLT} C. Bernert, T. Browning, J. D. Lichtman and J. Ter\"av\"ainen, Bounds on the exceptional set in the $abc$ conjecture, preprint, 2024, revised 2026. \href{https://arxiv.org/abs/2410.12234v2}{arXiv:2410.12234v2}.
\bibitem{Dahmen} S. R. Dahmen, Lower bounds for numbers of ABC-hits, \emph{Journal of Number Theory} \textbf{128} (2008), 1864--1873. \href{https://doi.org/10.1016/j.jnt.2007.06.009}{doi:10.1016/j.jnt.2007.06.009}.
\bibitem{DGS} P. Delsarte, J.-M. Goethals and J. J. Seidel, Spherical codes and designs, \emph{Geometriae Dedicata} \textbf{6} (1977), 363--388. \href{https://doi.org/10.1007/BF03187604}{doi:10.1007/BF03187604}.
\bibitem{FTFV} G. Fejes T\'oth, F. Fodor and V. V\'igh, The packing density of the $n$-dimensional cross-polytope, \emph{Discrete \& Computational Geometry} \textbf{54} (2015), 182--194. \href{https://arxiv.org/abs/1503.04571}{arXiv:1503.04571}.
\bibitem{GT} B. Green and T. Tao, Compressions, convex geometry and the Freiman--Bilu theorem, \emph{Quarterly Journal of Mathematics} \textbf{57} (2006), 495--504. \href{https://doi.org/10.1093/qmath/hal009}{doi:10.1093/qmath/hal009}.
\bibitem{Kane} D. M. Kane, On the number of ABC solutions with restricted radical sizes, \emph{Journal of Number Theory} \textbf{154} (2015), 32--43. \href{https://doi.org/10.1016/j.jnt.2014.09.021}{doi:10.1016/j.jnt.2014.09.021}.
\bibitem{KL} G. A. Kabatiansky and V. I. Levenshtein, Bounds for packings on a sphere and in space, \emph{Problems of Information Transmission} \textbf{14} (1978), 1--17 (English translation). \href{https://www.mathnet.ru/eng/ppi1518}{Math-Net.Ru}.
\bibitem{Li} R. Li, On the exceptional set in the $abc$ conjecture, preprint, 2025. \href{https://arxiv.org/abs/2507.02885}{arXiv:2507.02885}.
\bibitem{DLMF} F. W. J. Olver et al. (eds.), \emph{NIST Digital Library of Mathematical Functions}, Chapter 18, Orthogonal polynomials, in particular \href{https://dlmf.nist.gov/18.9}{Section 18.9}.
\bibitem{OAIabc} OpenAI, \emph{The abc conjecture}, preprint, 11 December 2026. \href{https://github.com/openai/math/blob/main/preprints/The-abc-conjecture-December-11-2026/paper.pdf}{Manuscript}. The claimed effective inequality is not a hypothesis of the results of this paper.
\bibitem{Rankin} R. A. Rankin, On sums of powers of linear forms. III, \emph{Proceedings of the Koninklijke Nederlandse Akademie van Wetenschappen} \textbf{51} (1948), 846--853 = \emph{Indagationes Mathematicae} \textbf{10} (1948), 274--281.
\bibitem{RST} O. Robert, C. L. Stewart and G. Tenenbaum, A refinement of the $abc$ conjecture, \emph{Bulletin of the London Mathematical Society} \textbf{46} (2014), 1156--1166. \href{https://doi.org/10.1112/blms/bdu069}{doi:10.1112/blms/bdu069}.
\bibitem{SSSZ} A. Sah, M. Sawhney, D. Stoner and Y. Zhao, Exponential improvements for superball packing upper bounds, \emph{Advances in Mathematics} \textbf{365} (2020), 107056. \href{https://arxiv.org/abs/1904.11462}{arXiv:1904.11462}.
\bibitem{ST} C. L. Stewart and R. Tijdeman, On the Oesterl\'e--Masser conjecture, \emph{Monatshefte f\"ur Mathematik} \textbf{102} (1986), 251--257. \href{https://doi.org/10.1007/BF01294603}{doi:10.1007/BF01294603}.
\bibitem{VF} M. van Frankenhuysen, A lower bound in the $abc$ conjecture, \emph{Journal of Number Theory} \textbf{82} (2000), 91--95. \href{https://doi.org/10.1006/jnth.1999.2484}{doi:10.1006/jnth.1999.2484}.
\end{thebibliography}
\end{document}